\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amssymb,amsmath,amsthm}
\usepackage{booktabs}
\PassOptionsToPackage{hyphens}{url}\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\SDS}{\mathrm{SDS}}
\newcommand{\ol}[1]{\overline{#1}}

\newcommand{\status}[1]{\par\smallskip\noindent{\small\textsc{Status.} #1}\par\smallskip}

\title[Building signed difference sets from smaller ones]{Building signed difference sets from
smaller ones: carry changes, Walsh layouts and quotient lifts, with sets of orders 288, 343, 384
and 432}
\author{A. J. Johnson}
\date{Version 1.1, 22 December 2026 (draft of 15 December; status lines updated 19 December; note on public lane records added 21 December; Theorem~\ref{thm:split} attributed to Hagita and Schmidt, 22 December). Not peer reviewed. Machine-drafted: no human has checked the
mathematics or the programs.}

\begin{document}
\sloppy

\begin{abstract}
A signed difference set $\SDS(v,k,\lambda)$ in a finite abelian group $G$ of order $v$ is a
function $d:G\to\{-1,0,1\}$ with $k$ nonzero values whose periodic autocorrelation is $\lambda$ at
every nonzero shift. We describe three ways of building such sets from smaller pieces. (1) Changing
a carry along a cyclic quotient of $G$: an exact criterion for a set to survive the change. For
square norms with self-conjugate prime factors, splitting a cyclic $p$-power factor always
succeeds; this is a special case of the folding theorem of Hagita and Schmidt (2001), restated here
for signed sets. (2) Walsh layouts: a set on $X\times Y$ with $|X|=16$ and
$X$ of exponent dividing $4$, assembled from one principal and several flat integer words on an
arbitrary finite abelian group $Y$. (3) Quotient lifts: a set of order $2q$ whose sums over the
cosets of a subgroup of order $2$ are $1-E$ for a set $E$ of order $q$. With explicit words found by
these methods, $\SDS(432,k,k-144)$ exists in each of the six abelian groups of order $432$ with
exponent dividing $36$ for $k\in\{152,160,184,200,240\}$; $\SDS(288,168,24)$ and
$\SDS(288,184,40)$ exist in $C_2\times C_{12}^2$, $C_2^3\times C_6^2$ and $C_2^2\times C_6\times
C_{12}$; $\SDS(384,68,4)$ exists in $C_2\times C_4^2\times C_{12}$ and $\SDS(384,72,8)$ in
$C_2^3\times C_4\times C_{12}$. We also give nine sets on $C_7^3$ and describe exclusions at orders
$324$, $343$ and $486$, most of which rest on exhaustive computer searches. Every object and
argument here was produced by AI systems. No person has checked the mathematics.
\end{abstract}

\maketitle

\noindent\textit{Status of this draft.} Machine-written. No human has read the proofs or the
programs. Every set row was checked by exact integer correlation by the program that found it, by
\texttt{tables.py} (in \texttt{anc/} of the archive), and by at least one separately written program
(Section~\ref{sec:ai}). Each theorem carries a status line saying which steps are argued in the
text, which are machine-checked, and which second checks exist. Labels on earlier work record what
was found in the sources read, and nothing more. Most lane records cited here are not public;
Section~\ref{sec:ai} says which are.

\section{Introduction}

Signed difference sets were introduced by Gordon~\cite{Gordon2023}; they contain ordinary
difference sets ($d\ge0$) and group developed weighing matrices ($\lambda=0$) as special cases.
Gordon's table~\cite{GordonTable} lists, for each abelian group of order below $500$, the
parameters allowed by the basic counting conditions, and the project dataset~\cite{Dataset112}
records a decision or an open status for each row, with a register of who decided it first.

This note is about three ways of getting a set on a larger group from sets or words on smaller
ones, and the rows of Gordon's table they decide. Section~\ref{sec:transfer} keeps the word and
changes the group law by one carry; it gives an exact criterion (Theorem~\ref{thm:twist}) and
restates, for signed sets, a case of the folding theorem of Hagita and
Schmidt~\cite{HagitaSchmidt2001} in which a split always works (Theorem~\ref{thm:split}; the
relation is spelled out in Remark~\ref{rem:hs}). Section~\ref{sec:cons} builds a set on
$X\times Y$, $|X|=16$, from words on $Y$ whose transforms all have one modulus
(Theorems~\ref{thm:mixed} and~\ref{thm:edges}). Section~\ref{sec:lift} lifts a set from a quotient
by a subgroup of order $2$ (Proposition~\ref{prop:lift}). Sections~\ref{sec:432}, \ref{sec:288}
and~\ref{sec:384} give sets of orders $432$, $288$ and $384$, most of them produced by these
methods, and
Section~\ref{sec:343} gives sets on $C_7^3$ found by a different method. Section~\ref{sec:excl}
gives exclusions at orders $324$, $343$ and $486$ with the arguments that reduce them to finite
searches. Section~\ref{sec:ai} says what was done by machine and what nobody has checked, and
Section~\ref{sec:credit} credits earlier work.

\section{Definitions and two standard facts}\label{sec:def}

Let $G$ be a finite abelian group, written additively, and $d:G\to\{-1,0,1\}$. Put
$C_d(t)=\sum_{x\in G}d(x)d(x-t)$ and $s=\sum_x d(x)$. Following Gordon~\cite{Gordon2023}, $d$ is an
$\SDS(v,k,\lambda)$ in $G$ if $|G|=v$, $C_d(0)=k$ and $C_d(t)=\lambda$ for $t\ne0$. Then
$n=k-\lambda$ and $s^2=k+\lambda(v-1)$. We write $P$ and $N$ for the sets where $d=1$ and $d=-1$,
so $|P|+|N|=k$ and $|P|-|N|=s$. For a character $\chi$ of $G$ put
$\chi(d)=\sum_x d(x)\chi(x)$. Groups are named by invariant factors, so $[2,6,36]$ is
$C_2\times C_6\times C_{36}$. An \emph{integer word} on $G$ is any function $G\to\Z$; its
transform is defined in the same way.

\begin{lemma}[spectral criterion]\label{lem:spec}
Let $d:G\to\{-1,0,1\}$, $|G|=v$, $n>0$. Then $d$ is an $\SDS(v,k,\lambda)$ with $k-\lambda=n$ if
and only if $|\chi(d)|^2=n$ for every nonprincipal $\chi$; in that case $k=|\{d\ne0\}|$ and
$\lambda=(s^2-n)/v$.
\end{lemma}

\begin{proof}
$|\chi(d)|^2=\sum_t C_d(t)\chi(t)$, so the forward direction is direct. Conversely, Fourier
inversion gives $C_d(t)=\frac1v\sum_\chi|\chi(d)|^2\ol{\chi(t)}=n[t=0]+(s^2-n)/v$, and
$C_d(0)=\sum d(x)^2$ is the size of the support.
\end{proof}

\begin{lemma}[self-conjugacy; Turyn~\cite{Turyn1965}]\label{lem:selfconj}
Let $m$ be a positive integer and $M$ an integer such that for every prime $p\mid M$ some power of
$p$ is $\equiv-1$ modulo the $p$-free part of $m$. If $z\in\Z[\zeta_m]$ and every Galois conjugate
of $z$ has absolute value $M$, then $z=M\varepsilon$ with $\varepsilon$ a root of unity in
$\Q(\zeta_m)$.
\end{lemma}

\begin{proof}
Under the hypothesis complex conjugation lies in the decomposition group of every prime $\mathfrak
p$ above $p$, so $v_{\mathfrak p}(z)=v_{\mathfrak p}(\ol z)$ and $2v_{\mathfrak p}(z)=v_{\mathfrak
p}(M^2)$. Hence $z/M$ is integral at every prime, and all its conjugates have absolute value $1$.
By Kronecker's theorem it is a root of unity.
\end{proof}

At $n=144$ and $m\mid36$ the hypothesis holds: $2^3\equiv-1\pmod 9$ and $3\equiv-1\pmod4$. The
Galois conjugates of $\chi(d)$ are values $\chi^u(d)$ of nonprincipal characters. So for an
$\SDS$ with $n=144$ in a group of exponent dividing $36$, every nonprincipal $\chi(d)$ is $12$
times a $36$th root of unity. We write $\zeta_t=e^{2\pi i/t}$ and $\mu_t$ for the group of $t$th
roots of unity.

\section{Changing a carry}\label{sec:transfer}

The first way of building a set from another one keeps the values of $d$ and changes the group
law. Theorem~\ref{thm:twist} decides exactly when this works for one change of carry along a
cyclic quotient; Corollaries~\ref{cor:digits} and~\ref{cor:carry2} are the cases of splitting and
joining digits; Theorem~\ref{thm:split} gives an arithmetic condition under which a split always
works. Theorem~\ref{thm:split} is not new: it is a special case of the folding theorem of Hagita and
Schmidt~\cite[Definition~4.4 and Theorem~4.6]{HagitaSchmidt2001}, as Remark~\ref{rem:hs} explains.
The lanes that produced this section did not cite that paper, although a project note of
28 November 2026 had already attributed digit folding to it; the attribution was not carried into
the supplement~\cite{Supplement} or into version~1.0 of this note. The statements and the
proofs given here are those of lane CARRYX~\cite{LaneCARRYX} (THEORY.md, Sections~1, 2 and~4), which
generalise the two carry lemmas of an earlier version of this draft (from lane
S432~\cite{LaneS432}). We have not searched for an earlier source of Theorem~\ref{thm:twist}.

\begin{theorem}[changing a carry]\label{thm:twist}
Let $G$ be a finite abelian group, $\theta$ a character of $G$ of order $A\ge2$ and $t\in\ker\theta$.
Write $\theta(x)=\zeta_A^{a(x)}$ with $0\le a(x)<A$ and define on the set $G$
\[x*y=x+y+c(x,y)\,t,\qquad c(x,y)=\Bigl\lfloor\frac{a(x)+a(y)}{A}\Bigr\rfloor.\]
Then $G_t=(G,*)$ is an abelian group. Let $d:G\to\{-1,0,1\}$ be an $\SDS(v,k,\lambda)$ with
$n=k-\lambda>0$ in one of $G$, $G_t$. For a character $\chi$ of $G$ and $0\le b<A$ put
$h^\chi_b=\sum_{a(x)=b}d(x)\chi(x)$. Then $d$ is an $\SDS(v,k,\lambda)$ in the other group if and
only if, for every $\chi$ with $\chi(t)\ne1$, exactly one of $h^\chi_0,\dots,h^\chi_{A-1}$ is
nonzero. When $d$ is an $\SDS$ in $G$ this is equivalent to
\[(\chi\theta)(d)^2=\chi(d)\,(\chi\theta^2)(d)\quad\text{for every $\chi$ with $\chi(t)\ne1$.}\]
\end{theorem}

\status{Proof below, rewritten for this draft from CARRYX (THEORY.md, Sections~1 and~4) and checked
line by line by the drafting model. CARRYX's \texttt{theory.py --check} compares both full Fourier
grids with the criterion on all small ternary arrays of several shapes; this lane reran it (pass).
No independent critic has read the general statement. No human check.}

\begin{proof}
\emph{The law.} Since $\theta(t)=1$, $\theta(x*y)=\theta(x)\theta(y)$, so
$a(x*y)=a(x)+a(y)-A\,c(x,y)$. Hence $c(x,y)+c(x*y,z)=\lfloor(a(x)+a(y)+a(z))/A\rfloor$, which is
symmetric in $x,y,z$, and $*$ is associative and commutative with identity $0$. If $x*y=x*y'$ then
$\theta(y)=\theta(y')$, so $c(x,y)=c(x,y')$ and $y=y'$; a finite cancellative commutative monoid is
a group.

\emph{Characters of $G_t$.} Let $\chi$ be a character of $G$ and $\delta^A=\chi(t)$. Then
$\psi_{\chi,\delta}(x)=\chi(x)\delta^{a(x)}$ is a character of $G_t$: by the formula for
$a(x*y)$, $\psi_{\chi,\delta}(x*y)=\chi(x)\chi(y)\chi(t)^{c}\delta^{a(x)+a(y)-Ac}
=\psi_{\chi,\delta}(x)\psi_{\chi,\delta}(y)$. On $\ker\theta$, where $a=0$, the two laws agree. If
$\psi_{\chi,\delta}=\psi_{\chi',\delta'}$, then $\chi$ and $\chi'$ agree on $\ker\theta$, so
$\chi'=\chi\theta^l$ for some $l$, and evaluating at an $x$ with $a(x)=1$ gives
$\delta'=\delta\zeta_A^{-l}$; conversely these pairs give the same function. So the $|G|\cdot A$
pairs give exactly $|G|$ characters, which are all the characters of $G_t$. If $\chi(t)=1$ the
characters $\psi_{\chi,\delta}$ are the characters $\chi\theta^l$ of $G$ and their values on $d$ are
unchanged. The principal character of $G_t$ is $\psi_{1,1}$, so the total of $d$ is the same in
both laws, and so is the number of nonzero values.

\emph{One line.} Fix $\chi$ with $\chi(t)\ne1$ and $\delta_0$ with $\delta_0^A=\chi(t)$, and write
$h_b=h^\chi_b$. The characters $\chi\theta^l$ of $G$ and $\psi_{\chi,\delta_0\zeta_A^l}$ of $G_t$
($l\in\Z/A$) are all nonprincipal, and their values on $d$ are the $A$-point transforms
\[\textstyle\sum_b\zeta_A^{lb}h_b\qquad\text{and}\qquad\sum_b\zeta_A^{lb}\delta_0^bh_b .\]
A vector has an $A$-point transform of constant squared modulus $n$ if and only if its cyclic
autocorrelation is $n$ at $0$ and $0$ at every $s\ne0$. For $0<s<A$ let
$U_s=\sum_{b<A-s}h_{b+s}\ol{h_b}$ and $V_s=\sum_{b\ge A-s}h_{b+s-A}\ol{h_b}$. The cyclic
autocorrelations at $s$ of $(h_b)$ and of $(\delta_0^bh_b)$ are $U_s+V_s$ and
$\delta_0^sU_s+\delta_0^{s-A}V_s$. By hypothesis one of the two lines has constant modulus $n$.
If both do, then $U_s(\delta_0^s-\delta_0^{s-A})=0$, and $\delta_0^A=\chi(t)\ne1$ gives $U_s=0$
for all $0<s<A$. If $b_1<b_2$ were the first and last indices with $h_b\ne0$, then
$U_{b_2-b_1}=h_{b_2}\ol{h_{b_1}}\ne0$. So at most one $h_b$ is nonzero, and at least one, since
$n>0$. Conversely, if only $h_{b_0}$ is nonzero, every value on both lines has modulus $|h_{b_0}|$,
which is $\sqrt n$ because one line is flat. Lemma~\ref{lem:spec} now gives both directions.

\emph{The ratio test.} If only $h_{b_0}$ is nonzero, $(\chi\theta^l)(d)=\zeta_A^{lb_0}h_{b_0}$ is
a geometric sequence in $l$, which gives the displayed identity. Conversely, apply the identity to
each $\chi\theta^l$ (note $\chi\theta^l(t)=\chi(t)$). All values on the line are nonzero, so the
ratio $\rho=(\chi\theta^{l+1})(d)/(\chi\theta^l)(d)$ does not depend on $l$, and $\rho^A=1$.
Inverting, $h_b=\frac1A\sum_l\chi(d)\rho^l\zeta_A^{-lb}$ is nonzero only for the $b$ with
$\rho=\zeta_A^b$.
\end{proof}

\begin{corollary}[splitting and joining digits]\label{cor:digits}
Let $X$ be a finite abelian group, $A,B\ge2$, and $\beta:X\times C_A\times C_B\to X\times C_{AB}$,
$(x,a,b)\mapsto(x,a+Ab)$ with $0\le a<A$, $0\le b<B$. Let $d$ be ternary on $X\times C_A\times C_B$
and $d'=d\circ\beta^{-1}$, and suppose one of $d,d'$ is an $\SDS$ with $n>0$. Then the other is an
$\SDS$ with the same parameters if and only if, for every character $\psi$ of $X$ and every
$j\in\{1,\dots,B-1\}$, the function
\[a\longmapsto h_a=\sum_{x,b}d(x,a,b)\,\psi(x)\,\zeta_B^{jb}\]
has exactly one nonzero value.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:twist} to $G=X\times C_A\times C_B$, $\theta(x,a,b)=\zeta_A^a$ and
$t=(0,0,1)$. Then $(x,a,b)*(x',a',b')=(x+x',a+a'-Ac,b+b'+c)$ with $c=\lfloor(a+a')/A\rfloor$, and
$\beta(x*y)=\beta(x)+\beta(y)$ in $X\times C_{AB}$, so $\beta$ is an isomorphism from $G_t$. A
character $\chi=(\psi,\zeta_A^{l\cdot},\zeta_B^{j\cdot})$ has $\chi(t)=\zeta_B^j$, and
$h^\chi_a=\zeta_A^{la}h_a$ has the same support as $h_a$.
\end{proof}

With $A=B=3$ and $X$ replaced by $X\times C_3$ this is the criterion for ``joining two ternary
digits'' that produced word $014$ of Table~\ref{tab:432} from LSEARCH word $086$. With $A=B=2$ it
reads as follows.

\begin{corollary}[a carry at 2]\label{cor:carry2}
Let $Y$ be a finite abelian group, $G=Y\times C_2\times C_2$ with coordinates $(y,e,w)$, $G'=Y\times
C_4$ and $\gamma(y,e,w)=(y,e+2w)$. For $d:G\to\{-1,0,1\}$ and a character $\varphi$ of $Y$ put
$d_{e,w}=\sum_yd(y,e,w)\varphi(y)$, $A_\varphi=d_{0,0}-d_{0,1}$, $B_\varphi=d_{1,0}-d_{1,1}$. If
$d$ is an $\SDS$ in $G$, or $d\circ\gamma^{-1}$ is one in $G'$, then both are $\SDS$s with the same
parameters if and only if $A_\varphi B_\varphi=0$ for every $\varphi$.
\end{corollary}

\begin{proof}
In Corollary~\ref{cor:digits} with $A=B=2$, $j=1$, one has $h_0=A_\varphi$ and $h_1=B_\varphi$, and
$|h_0|^2+|h_1|^2=n>0$ by Parseval on the line, so exactly one is nonzero if and only if
$A_\varphi B_\varphi=0$.
\end{proof}

The next theorem says that for some norms the condition of Corollary~\ref{cor:digits} always holds
when a cyclic $p$-power factor is split. It is a case of the folding theorem of Hagita and
Schmidt~\cite{HagitaSchmidt2001}; see Remark~\ref{rem:hs}.

\begin{theorem}[automatic splitting; a case of Hagita and Schmidt~{\cite[Theorem~4.6]{HagitaSchmidt2001}}]\label{thm:split}
Let $p$ be a prime, $r,b\ge1$, and $X$ a finite abelian group whose exponent is divisible by at most
the first power of $p$. Put $G=X\times C_{p^{r+b}}$, $G'=X\times C_{p^r}\times C_{p^b}$, and let
$\beta:G'\to G$ be the bijection of Corollary~\ref{cor:digits}. Let $n=M^2$ with $M$ a positive
integer such that, for every prime $q\mid M$, some power of $q$ is $\equiv-1$ modulo the $q$-free
part of the exponent of $G$. If $d$ is an $\SDS(v,k,\lambda)$ in $G$ with $k-\lambda=n$, then
$d\circ\beta$ is an $\SDS(v,k,\lambda)$ in $G'$.
\end{theorem}

\status{The statement follows from Hagita and Schmidt~\cite[Theorem~4.6]{HagitaSchmidt2001}
(Remark~\ref{rem:hs}), a published and refereed source. The proof below is a second, self-contained
route, written for this draft along the lines of the S432 proof of its case $p=3$,
$r=b=1$, and checked by the drafting model. It is a special case of CARRYX's Section~2, which also
treats norms that are not squares under a weaker congruence condition; that more general proof is
not reproduced or checked here. The case $p=3$, $r=b=1$, $n=144$ (the earlier Theorem~3.1 of this
draft) was checked by NEWCRIT2, which agrees. No human check.}

\begin{proof}
Write $A=p^r$, $B=p^b$, $m'$ for the $p$-free part of the exponent of $X$. By
Corollary~\ref{cor:digits} it suffices to fix a character $\psi$ of $X$ and $1\le j<B$ and show
that $h_a=\sum_{x,b}d(\beta(x,a,b))\psi(x)\zeta_B^{jb}$ has one nonzero value. Let $p^\delta$ be the
order of $\zeta_B^j$, so $1\le\delta\le b$, and put $\eta=\zeta_{AB}^j$, of order $p^{r+\delta}$.
The transform of $d$ at the nonprincipal character $(\psi,\zeta_{AB}^{j\cdot})$ is
$z=\sum_{a=0}^{A-1}h_a\eta^a$, because $\zeta_{AB}^{j(a+Ab)}=\eta^a\zeta_B^{jb}$.

All $h_a$ lie in $K=\Q(\zeta_{m'p^\delta})$, since $\psi$ takes values in $\mu_{m'}\cdot\mu_p$ and
$\delta\ge1$. Put $L=K(\eta)=\Q(\zeta_{m'p^{r+\delta}})$; then $[L:K]=\varphi(p^{r+\delta})/
\varphi(p^\delta)=p^r=A$, so $1,\eta,\dots,\eta^{A-1}$ is a basis of $L$ over $K$. By
Lemma~\ref{lem:selfconj}, applied with $m$ the exponent of $G$ (the Galois conjugates of $z$ are
values of $d$ at nonprincipal characters), $z=M\varepsilon$ with $\varepsilon$ a root of unity in
$L$. Every root of unity of $L$ lies in $\pm\mu_N$, $N=m'p^{r+\delta}$, and $\mu_{p^{r+\delta}}$ is
generated by $\eta$, so $\varepsilon=\varepsilon_1\eta^c$ with $\varepsilon_1\in\pm\mu_{m'}\subset
K$. Write $c=a_0+Ac'$ with $0\le a_0<A$; then $\eta^{Ac'}\in\mu_{p^\delta}\subset
K$. So $z=u\,\eta^{a_0}$ with $u=M\varepsilon_1\eta^{Ac'}\in K$, and comparing coordinates in the
basis gives $h_{a_0}=u\ne0$ and $h_a=0$ for $a\ne a_0$.
\end{proof}

The hypothesis on $X$ is needed: the project supplement~\cite{Supplement} notes that
$\SDS(256,70,6)$ has a set on $[2,4,32]$ and none on $[2,2,2,32]$. The congruence hypothesis enters only through Lemma~\ref{lem:selfconj}; for instance with a
factor $C_8$ the prime $3$ is not self-conjugate modulo $8$. Theorem~\ref{thm:split} transfers words
in one direction only; for $C_9$ against $C_3^2$ the counts in CARRYX's numerical check (57 ternary
arrays work in the joined law, 111 in the split law) show that no reverse statement holds for all
words.

\begin{corollary}\label{cor:auto}
\begin{enumerate}
\item[(a)] Let $n=144$ and $v=432$. A set on $[12,36]$ gives one on $[3,12,12]$, and a set on
$[2,6,36]$ gives one on $[2,2,6,18]$, $[6,6,12]$ and $[2,6,6,6]$, with the same parameters.
\item[(b)] Let $n=324$ and $v=486$. A set on $[3,3,54]$ gives one on $[3,3,3,18]$ and on
$[3,3,3,3,6]$.
\end{enumerate}
\end{corollary}

\begin{proof}
Each statement is also a single folding in the sense of~\cite{HagitaSchmidt2001}
(Remark~\ref{rem:hs}). (a) $M=12$ and the exponent divides $36$: $2^3\equiv-1\pmod9$ and $3\equiv-1\pmod4$. Splitting
$C_9$ ($p=3$, $r=b=1$) needs the other factors to have $3$-exponent at most $3$, and splitting $C_4$
($p=2$, $r=b=1$) needs the other factors to have $2$-exponent at most $2$. From $[12,36]$ only the
$C_9$ split applies; from $[2,6,36]=C_2^2\times C_4\times C_3\times C_9$ both apply, in either
order. (b) $M=18$ and the exponent divides $54$: $2^9\equiv-1\pmod{27}$ and $3\equiv-1\pmod2$.
Split $C_{27}$ as $C_3\times C_9$ ($r=1$, $b=2$), then $C_9$ as $C_3^2$.
\end{proof}

\begin{remark}[relation to the folding theorem of Hagita and Schmidt]\label{rem:hs}
Hagita and Schmidt~\cite{HagitaSchmidt2001} consider a group $\Z_{p^m}\times T$ with $m\ge2$ and
$p^2\nmid\exp T$, an arbitrary abelian group $P$ of order $p^m$, and the bijection
$f:\Z_{p^m}\times T\to P\times T$ that is the identity on $T$ and sends $i\in\{0,\dots,p^m-1\}$ to
the $i$th element of $P$ in lexicographic order (their $p$-folding, Section~4). An element $D$ of
the integral group ring is $p$-foldable (their Definition~4.4) if for every such $f$ and every
nontrivial character $\chi$ of $P\times T$ there are a root of unity $\eta$ and a nontrivial
character $\tau$ of $\Z_{p^m}\times T$ with $\chi(f(D))=\eta\,\tau(D)$. Their Theorem~4.6 says that
$D$ is $p$-foldable whenever its character values essentially lie in $\Q(\zeta_p,\zeta_{\exp T})$,
that is, lie in that field after multiplication by suitable roots of unity; their Theorem~4.5
draws the conclusion for difference sets, relative difference sets and group invariant weighing
matrices, and their Section~6 gives a test of the field condition by Schmidt's field descent.

Theorem~\ref{thm:split} is the case $T=X$, $m=r+b$, $P=C_{p^b}\times C_{p^r}$. For this $P$ the
inverse of their lexicographic map is $(a_1,a_2)\mapsto a_1p^r+a_2$ with $0\le a_1<p^b$,
$0\le a_2<p^r$, which is our $\beta$ after exchanging the two coordinates. Their hypothesis
$p^2\nmid\exp T$ is our hypothesis on $X$. Under our congruence hypothesis
Lemma~\ref{lem:selfconj} gives $\chi(d)=M\varepsilon$ with $\varepsilon$ a root of unity, so the
character values essentially lie in $\Q$, and their Theorem~4.6 applies. Since $f$ only moves
coefficients, $f(d)$ is again ternary with the same number of nonzero values and the same total,
and by their Definition~4.4 all its nontrivial character values have modulus $M$; by
Lemma~\ref{lem:spec} it is an $\SDS$ with the same parameters. For $\lambda=0$ this is their
Theorem~4.5(c) and for $d\ge0$ their Theorem~4.5(a); for a signed set with $\lambda\ne0$ the only
addition is this use of Lemma~\ref{lem:spec}.

Their theorem is more general than Theorem~\ref{thm:split} in three ways. It covers $b=1$ and
$b\ge2$ alike; it reaches every abelian group $P$ of order $p^{r+b}$ in one step, so the repeated
splits in Corollary~\ref{cor:auto} are single foldings; and it needs only the field condition, of
which a square norm with self-conjugate prime factors is one sufficient case. The key step of our
proof, that exactly one $h_a$ is nonzero, corresponds to their Lemma~4.2, proved there from the
same linear independence of powers of a $p$-power root of unity (their Result~3.1). Nothing in
Theorem~\ref{thm:split} or Corollary~\ref{cor:auto} should be read as a new result of this note.
Theorem~\ref{thm:twist} treats a single change of carry for an arbitrary cyclic quotient, without a
field condition, and gives a criterion that is necessary and sufficient for a given set;
we did not find that statement in~\cite{HagitaSchmidt2001}, and we have not searched further.
\end{remark}

These are implications only. No set is known on $[3,3,54]$ at $n=324$, nor on $[2,6,36]$ at
$(432,320,176)$, which CARRYX names as its main search lead; lane W432~\cite{LaneW432} searched
for one there without success. CARRYX (THEORY.md, Section~5) also gives an exact test for an
arbitrary recutting of the digits of all primes at once; it is a direct expansion of the
transforms and is not used here.

\section{Walsh layouts}\label{sec:cons}

The second way of building a set assembles it on $X\times Y$, with $|X|=16$, from words on a smaller
abelian group $Y$. In this section $Y$ is any finite abelian group, of order $q$, and $m\ge1$ is an
integer. Call an integer word on $Y$ \emph{flat} if all its transforms, the principal one included,
have modulus $m$, and \emph{principal with sum $p$} if its sum is $p$ and all its nonprincipal
transforms have modulus $m$. The earlier version of this draft stated the two layouts below for
$|Y|=27$ and $m=3$; lane N144~\cite{LaneN144} (THEORY.md) observed that the proofs use neither the
order of $Y$ nor coprimality with $X$, and used an even $Y$.

\begin{lemma}\label{lem:principal}
\begin{enumerate}
\item[(i)] If $f$ is flat with sum $\sigma m$, $\sigma=\pm1$, and $c\in\Z$, then $c+f$ is principal
with sum $cq+\sigma m$.
\item[(ii)] A principal word $a$ with sum $p$ has autocorrelation $m^2+u$ at $0$ and $u$ at every
other shift, where $u=(p^2-m^2)/q$; in particular $q\mid p^2-m^2$.
\item[(iii)] Let $|X|=16$. If $D:X\times Y\to\{-1,0,1\}$ has total $4p$ and every nonprincipal
transform of modulus $4m$, then $D$ is an $\SDS(16q,k,\lambda)$ with $k-\lambda=16m^2$ and
$\lambda=(p^2-m^2)/q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A nonprincipal character kills constants. (ii) By inversion the autocorrelation at $t$ is
$\frac1q\bigl(p^2+m^2\sum_{\chi\ne1}\ol{\chi(t)}\bigr)=\frac1q(p^2-m^2)+m^2[t=0]$. (iii)
Lemma~\ref{lem:spec} with $s=4p$, $n=16m^2$, $v=16q$.
\end{proof}

\begin{theorem}[mixed fibres]\label{thm:mixed}
Write the points of $C_2^4$ as $(w,e,x)$ with $w,e\in\F_2$, $x\in\F_2^2$. Let $a$ be principal with
sum $p$, $f_{\alpha,\beta}$ flat for $(\alpha,\beta)\in\F_2\times\F_2^2\setminus\{(0,0)\}$,
$f_{0,0}=a$, and
\[F(e,x,y)=\tfrac12\sum_{\alpha,\beta}(-1)^{\alpha e+\beta\cdot x}f_{\alpha,\beta}(y).\]
Let $\F_2^2=\Pi_0\sqcup\Pi_1$ be a partition of the characters of $x$, let $g_\beta$ be flat for
every $\beta$, and $T(e,x,y)=\sum_{\beta\in\Pi_e}(-1)^{\beta\cdot x}g_\beta(y)$. If $F$ and $T$
are integral, $F\equiv T\pmod 2$ and $|F|+|T|\le2$ pointwise, then
\[D(w,e,x,y)=\tfrac12\bigl(F(e,x,y)+(-1)^wT(e,x,y)\bigr)\]
is an $\SDS(16q,k,\lambda)$ in $C_2^4\times Y$ with $k-\lambda=16m^2$ and
$\lambda=(p^2-m^2)/q$, and $D\circ\gamma^{-1}$, with $\gamma$ the carry $(e,w)\mapsto e+2w$, is
one in $C_2^2\times C_4\times Y$.
\end{theorem}

\status{Proof below, from the S432 record (STRUCTURE.md, ``Mixed fibres'') and N144 (THEORY.md),
checked by the drafting model. The case $q=27$, $m=3$ was checked by NEWCRIT2, which agrees. The
witnesses use a partition into two pairs; the proof does not need that. No human check.}

\begin{proof}
The hypotheses make $D$ integral with $|D|\le\frac12(|F|+|T|)\le1$. Characters of $C_2^4\times Y$
are $(-1)^{\gamma w+\alpha e+\beta\cdot x}\chi(y)$ with $\gamma\in\F_2$.

For $\gamma=0$ the sum over $w$ gives $F$, and Walsh inversion over the $8$ points $(e,x)$ gives
the transform $\frac12\cdot8\,\chi(f_{\alpha,\beta})=4\chi(f_{\alpha,\beta})$. This is $4p$ at the
principal character and has modulus $4m$ elsewhere.

For $\gamma=1$ the alternating sum over $w$ gives $T$, and
\[\sum_{e,x}(-1)^{\alpha e+\beta\cdot x}\sum_{\beta'\in\Pi_e}(-1)^{\beta'\cdot x}\chi(g_{\beta'})
=\sum_e(-1)^{\alpha e}\,4[\beta\in\Pi_e]\,\chi(g_\beta)=\pm4\chi(g_\beta),\]
of modulus $4m$. Lemma~\ref{lem:principal}(iii) gives the first claim. For the second apply
Corollary~\ref{cor:carry2} with the remaining group $\F_2^2\times Y$: at $\varphi=(\beta,\chi)$
one has $A_\varphi=4[\beta\in\Pi_0]\chi(g_\beta)$ and $B_\varphi=4[\beta\in\Pi_1]\chi(g_\beta)$,
and at most one is nonzero because $\Pi_0\cap\Pi_1=\emptyset$.
\end{proof}

Where both $F$ and $T$ are nonzero in a fibre, $|F|+|T|\le2$ forces $|F|=|T|=1$, and the two
entries of the fibre are $0$ and $\pm1$; where $T=\pm2$, $F=0$ and the fibre carries opposite
signs. This overlap of the two pieces is what the S432 search used beyond the disjoint layers of
LSEARCH~\cite{LaneLSEARCH}.

\begin{theorem}[edges]\label{thm:edges}
Let $X$ be $C_4^2$, with points $l+2h$, or $C_2^4$, with points $(l,h)$; in both cases
$l,h\in\{0,1\}^2$. Let $W_0=a$ be principal with sum $p$ and $W_r$ flat on $Y$ for
$r\in\F_2^2\setminus\{0\}$, and put $A_l=\frac12\sum_r(-1)^{r\cdot l}W_r$. For each of the six edges
$e=\{l,l'\}$ of the complete graph on $\{0,1\}^2$ let $R_e$ be flat, let $q_e$ be the nonzero vector
of $\F_2^2$ orthogonal to $l+l'$ (mod 2), and choose signs $\sigma(l,e),\sigma(l',e)\in\{\pm1\}$.
Put
\[\rho_e=\sigma(l,e)\sigma(l',e)\,i^{q_e\cdot(l'-l)}\ \text{if $X=C_4^2$},\qquad
\rho_e=\sigma(l,e)\sigma(l',e)\ \text{if $X=C_2^4$},\]
with the integer dot product; $\rho_e=\pm1$. Suppose that $\rho_e=-\rho_{e'}$ for each of the three
pairs of parallel edges ($l+l'$ equal mod 2). If every value of
\[D(l,h,y)=\tfrac12\Bigl(A_l(y)+\sum_{e\ni l}\sigma(l,e)(-1)^{q_e\cdot h}R_e(y)\Bigr)\]
lies in $\{-1,0,1\}$, then $D$ is an $\SDS(16q,k,\lambda)$ in $X\times Y$ with $k-\lambda=16m^2$
and $\lambda=(p^2-m^2)/q$.
\end{theorem}

\status{Proof below. The case $X=C_4^2$, $q=27$, $m=3$ is the S432 record (STRUCTURE.md, ``Six
edges''), checked by NEWCRIT2, which agrees; the case $X=C_2^4$ (``split edges'') and general $Y$
are from N144 (REPORT.md, THEORY.md). Checked by the drafting model. No human check.}

\begin{proof}
Since $q_e\perp l+l'$, the integer $q_e\cdot(l'-l)$ is even, so $\rho_e=\pm1$, and it does not
depend on the order of $l,l'$. The three nonzero vectors of $\F_2^2$ are each orthogonal to exactly
one nonzero vector, so each nonzero $q$ equals $q_e$ for exactly the two edges of one parallel pair.

Take $X=C_4^2$. A character is $f\mapsto i^{f\cdot(l+2h)}$ with $f=q+2r$, $q,r\in\{0,1\}^2$, and
$i^{f\cdot(l+2h)}=i^{q\cdot l}(-1)^{r\cdot l}(-1)^{q\cdot h}$. Sum $D$ against this and $\chi(y)$,
over $h$ first: the $A_l$ term gives $4[q=0]$ and the edge term of $e$ gives $4[q=q_e]$.

If $q=0$, the transform is $2\sum_l(-1)^{r\cdot l}\chi(A_l)=4\chi(W_r)$: this is $4p$ at the
principal character and has modulus $4m$ otherwise.

If $q\ne0$, only the two parallel edges $e,e'$ with $q_e=q_{e'}=q$ contribute, and the transform is
$2\sum_{E\in\{e,e'\}}\chi(R_E)\,c_E$ with $c_E=\sum_{l\in E}\sigma(l,E)i^{q\cdot l}(-1)^{r\cdot l}$.
For $E=\{l,l'\}$,
$c_E=\sigma(l,E)i^{q\cdot l}(-1)^{r\cdot l}\bigl(1+\rho_E(-1)^{r\cdot(l+l')}\bigr)$, and
$(-1)^{r\cdot(l+l')}$ is the same for $e$ and $e'$. Since $\rho_e=-\rho_{e'}$, exactly one bracket
is $2$ and the other $0$. The transform is therefore $4$ times a unit times $\chi(R_E)$ for one
$E$, of modulus $4m$.

For $X=C_2^4$ the characters are $(-1)^{f\cdot l+g\cdot h}$, $f,g\in\F_2^2$. Summing over $h$ gives
$4[g=0]$ for the $A_l$ term and $4[g=q_e]$ for the edge terms. For $g=0$ the transform is
$4\chi(W_f)$ as before. For $g\ne0$ it is $2\sum_E\chi(R_E)\sigma(l,E)(-1)^{f\cdot
l}(1+\rho_E(-1)^{f\cdot(l+l')})$ over the parallel pair with $q_E=g$, and the same argument
applies. Lemma~\ref{lem:principal}(iii) finishes the proof.
\end{proof}

In the S432 program for $C_4^2$ the vertices are $0,1,2,3$ in binary and the products
$\sigma\sigma'$ on the edges $01,02,03,12,13,23$ are $+,+,-,-,-,-$; on the parallel pair
$\{03,12\}$ the dot products $q\cdot(l'-l)$ are $2$ and $0$, which supplies the required opposite
sign. For $C_2^4$ there is no phase, and N144 uses $+,+,+,-,-,-$.

\begin{remark}
Theorems~\ref{thm:mixed} and~\ref{thm:edges} split the characters of $X$ among pieces with
disjoint spectral support. N144 (THEORY.md, ``Binary subspaces'') states one layout of this kind
for every $2$-group $X$ of exponent dividing $4$, of which both theorems are instances; its proof
there is a sketch and is not reproduced here. The mechanism is that of the covering extended
building sets of Davis and Jedwab~\cite{DavisJedwab1997}, of the ternary blocks with zero
cross-correlation in Arasu and Hollon~\cite[Theorem~3.7]{ArasuHollon2013}, credited there to Arasu
and Dillon~\cite{ArasuDillon1999}, and of Leung and Schmidt~\cite[equation~(1)]{LeungSchmidt2018},
and the project's note on disjoint spectra~\cite{LaneBSNOTE} states a signed version for blocks in
distinct cosets. The pieces here are not placed in distinct cosets: they share fibres and may
cancel there. A statement of exactly this form was not found in the sources read; this is a
limited comparison, not a priority claim.
\end{remark}

\section{Quotient lifts}\label{sec:lift}

The third way builds a set of order $2q$ from one of order $q$ with the same norm, by prescribing
the fibre sums over a subgroup of order $2$.

\begin{proposition}[lifting through a subgroup of order 2]\label{prop:lift}
Let $G$ be a finite abelian group, $z\in G$ of order $2$, $\pi:G\to Q=G/\langle z\rangle$, and
$d:G\to\{-1,0,1\}$. Put $U(\pi(x))=d(x)+d(x+z)$. Then $d$ is an $\SDS$ with $k-\lambda=n$ if and
only if
\begin{enumerate}
\item[(a)] $|\chi(U)|^2=n$ for every nonprincipal character $\chi$ of $Q$, and
\item[(b)] $|\psi(d)|^2=n$ for every character $\psi$ of $G$ with $\psi(z)=-1$.
\end{enumerate}
Each fibre is determined by $U$ up to the following choices: $U=\pm2$ forces $(\pm1,\pm1)$, $U=\pm1$
leaves two placements of one sign, and $U=0$ allows $(0,0)$ or a pair of opposite signs. If $E$ is
an $\SDS$ in $Q$ with norm $n$ and total $s_E$, then $U=1-E$ satisfies (a); its fibres are
$(1,1)$ where $E=-1$, one $+1$ where $E=0$, and empty or an opposite pair where $E=1$. A lift then
has total $|Q|-s_E$ and weight $2\,|\{E=-1\}|+|\{E=0\}|+2N_0$, where $N_0$ is the number of opposite
pairs.
\end{proposition}

\begin{proof}
The characters with $\psi(z)=1$ are the $\chi\circ\pi$, and $(\chi\circ\pi)(d)=\chi(U)$; apply
Lemma~\ref{lem:spec}. The fibre statements are the solutions of $d(x)+d(x+z)=U$ in $\{-1,0,1\}$. For
nonprincipal $\chi$, $\chi(1-E)=-\chi(E)$.
\end{proof}

\status{Elementary; written for this draft from S384B~\cite{LaneS384B} (REPORT.md). No human check.}

Condition (b) is what remains to be solved. For $\psi(z)=-1$, $\psi(d)=\sum_{u\in
Q}W(u)\psi(x_u)$ with $W(u)=d(x_u)-d(x_u+z)$ for a section $u\mapsto x_u$, and the fibre rules
bound $W$: $W=0$ on fibres with $|U|=2$, $W=\pm1$ where $|U|=1$, and $W\in\{0,\pm2\}$ where $U=0$.
S384B also uses an affine version $U=\alpha E+\beta$ with integers $\alpha,\beta$, which needs
$|\alpha|\sqrt{n_E}=\sqrt n$; for the two sets of Section~\ref{sec:384}, $\alpha=-1$, $\beta=1$.
Lane S384B solved (b) by an integer program over the fibre choices, with an extra condition
that is not needed for (b): for every character odd on $z$, exactly one of the three cosets of
the subgroup of index $3$ carries a nonzero partial transform. Nothing about
the solver is needed to check the result, which is an explicit word.

\section{The sets of order 432}\label{sec:432}

\begin{theorem}\label{thm:432}
Let $G$ be an abelian group of order $432$ whose exponent divides $36$, and
$k\in\{152,160,184,200,240\}$. Then an $\SDS(432,k,k-144)$ exists in $G$.
\end{theorem}

\status{Proof by the 30 explicit words of Table~\ref{tab:432}, each checked by exact integer
correlation at all $432$ shifts. Second check by an independent critic: 6 of the 26 lane words
(NEWCRIT~\cite{LaneNEWCRIT}), the other 20 (NEWCRIT2~\cite{LaneNEWCRIT2}); both agree. Lean: all 26
lane words have kernel proofs (6 in NEWLEAN~\cite{LaneNEWLEAN}, 20 in
NEWLEAN2~\cite{LaneNEWLEANtwo}), and the cross-family audit of these Lean statements (lane
LAUDIT13~\cite{LaneLAUDIT}) passes for all 26. The 4 release words passed the release~1.12 gate.}

\begin{proof}
The Sylow $2$-subgroup is $C_2^4$, $C_2^2\times C_4$ or $C_4^2$ and the Sylow $3$-subgroup is $C_3^3$
or $C_3\times C_9$, which gives the six groups $[2,2,6,18]$, $[2,6,36]$, $[12,36]$, $[2,6,6,6]$,
$[6,6,12]$, $[3,12,12]$. Table~\ref{tab:432} lists a word for every pair $(G,k)$; four of them, at
$k=240$, are the words of release~1.12~\cite{Dataset112}. \texttt{tables.py} checks each word
exactly.
\end{proof}

By Corollary~\ref{cor:auto}(a) the words on $[12,36]$ and $[2,6,36]$ already give sets on the
other four groups, so $20$ of the $30$ words are logically redundant; they are kept as independent
witnesses. Several were in fact obtained by transfer: row $005$ by the carry of
Corollary~\ref{cor:carry2} from LSEARCH word $070$, and row $014$ by joining two ternary digits
(Corollary~\ref{cor:digits}) from LSEARCH word $086$. The remaining S432 words come from
Theorems~\ref{thm:mixed} and~\ref{thm:edges}, with principal and flat words on $C_3\times C_9$
produced by inverting signed Ramanujan sums over the seven Galois orbits of characters, and a
search for pieces whose parities and support masks fit (S432 report~\cite{LaneS432}). Lane N144
later rebuilt all $26$ lane keys by a second route (extracting the component words, re-searching
the signs and applying the digit maps); its words pass the same exact checks and are not listed
separately.

\begin{corollary}\label{cor:432}
For these five $k$, and assuming the $45$ no-set entries of release~1.12 for the other nine
abelian groups of order $432$, an $\SDS(432,k,k-144)$ exists in an abelian group $G$ of order $432$
if and only if the exponent of $G$ divides $36$.
\end{corollary}

The nine other groups have a Sylow factor of exponent $8$, $16$ or $27$. Their $45$ exclusions are
inputs, not reproved here; Section~\ref{sec:credit} gives their credits.

% begin inlined generated/tables.tex
% Generated by tables.py. Do not edit by hand.
\begin{table}[ht]\centering\scriptsize\setlength{\tabcolsep}{3pt}
\caption{Signed difference sets of order 432 with $n=144$. Every Lean row theorem in this table has its statement audited as pass by lane LAUDIT13.}\label{tab:432}
\begin{tabular}{rrlrrllll}\toprule
$k$ & $\lambda$ & group & $|P|$ & $|N|$ & SHA256 (first 12) & lane, method & second check & Lean \\\midrule
152 & 8 & $[12,36]$ & 106 & 46 & \texttt{9c9114fff147} & S432, six edges & NEWCRIT2 agree & NewLean2 proved \\
152 & 8 & $[2,2,6,18]$ & 106 & 46 & \texttt{b91d2d02eb29} & S432, mixed fibres & NEWCRIT2 agree & NewLean2 proved \\
152 & 8 & $[2,6,36]$ & 106 & 46 & \texttt{feea158f2152} & S432, mixed fibres & NEWCRIT2 agree & NewLean2 proved \\
152 & 8 & $[2,6,6,6]$ & 106 & 46 & \texttt{db343df3968d} & S432, mixed fibres & NEWCRIT2 agree & NewLean2 proved \\
152 & 8 & $[3,12,12]$ & 106 & 46 & \texttt{cb2508dd57b8} & S432, six edges & NEWCRIT2 agree & NewLean2 proved \\
152 & 8 & $[6,6,12]$ & 106 & 46 & \texttt{f92f08646596} & S432, mixed fibres & NEWCRIT2 agree & NewLean2 proved \\
160 & 16 & $[12,36]$ & 122 & 38 & \texttt{9a2e1989fd1c} & S432, six edges & NEWCRIT2 agree & NewLean2 proved \\
160 & 16 & $[2,2,6,18]$ & 122 & 38 & \texttt{c2919ac4745b} & S432, mixed fibres & NEWCRIT2 agree & NewLean2 proved \\
160 & 16 & $[2,6,36]$ & 122 & 38 & \texttt{d349ec0daa78} & S432, mixed fibres & NEWCRIT2 agree & NewLean2 proved \\
160 & 16 & $[3,12,12]$ & 122 & 38 & \texttt{b8a1f17335f6} & S432, six edges & NEWCRIT2 agree & NewLean2 proved \\
160 & 16 & $[6,6,12]$ & 122 & 38 & \texttt{48f2f2a4e51c} & S432, carry from L070 & NEWCRIT2 agree & NewLean2 proved \\
160 & 16 & $[2,6,6,6]$ & 122 & 38 & \texttt{33c6731558ac} & LSEARCH, cyclic layers & NEWCRIT agree & NewLean proved \\
184 & 40 & $[12,36]$ & 158 & 26 & \texttt{60e950585d32} & S432, six edges & NEWCRIT2 agree & NewLean2 proved \\
184 & 40 & $[2,2,6,18]$ & 158 & 26 & \texttt{e80cfb3833ab} & S432, mixed fibres & NEWCRIT2 agree & NewLean2 proved \\
184 & 40 & $[2,6,36]$ & 158 & 26 & \texttt{1a583b08900c} & S432, mixed fibres & NEWCRIT2 agree & NewLean2 proved \\
184 & 40 & $[3,12,12]$ & 158 & 26 & \texttt{cc2d44e5fcbd} & S432, six edges & NEWCRIT2 agree & NewLean2 proved \\
184 & 40 & $[2,6,6,6]$ & 158 & 26 & \texttt{6e9885b5a839} & LSEARCH, cyclic layers & NEWCRIT agree & NewLean proved \\
184 & 40 & $[6,6,12]$ & 158 & 26 & \texttt{2a11f000a481} & LSEARCH, cyclic layers & NEWCRIT agree & NewLean proved \\
200 & 56 & $[12,36]$ & 178 & 22 & \texttt{761b4fc28ff4} & S432, six edges & NEWCRIT2 agree & NewLean2 proved \\
200 & 56 & $[2,2,6,18]$ & 178 & 22 & \texttt{1f71234de562} & S432, mixed fibres & NEWCRIT2 agree & NewLean2 proved \\
200 & 56 & $[2,6,36]$ & 178 & 22 & \texttt{c0c5502a8eed} & S432, mixed fibres & NEWCRIT2 agree & NewLean2 proved \\
200 & 56 & $[3,12,12]$ & 178 & 22 & \texttt{fe049663dfdf} & S432, six edges & NEWCRIT2 agree & NewLean2 proved \\
200 & 56 & $[2,6,6,6]$ & 178 & 22 & \texttt{a5e57a574f6d} & LSEARCH, cyclic layers & NEWCRIT agree & NewLean proved \\
200 & 56 & $[6,6,12]$ & 178 & 22 & \texttt{df1e78809d73} & LSEARCH, cyclic layers & NEWCRIT agree & NewLean proved \\
240 & 96 & $[12,36]$ & 222 & 18 & \texttt{ac7fd45af9b9} & S432, carry from L086 & NEWCRIT2 agree & NewLean2 proved \\
240 & 96 & $[3,12,12]$ & 222 & 18 & \texttt{17e5834b0c5b} & LSEARCH, cyclic layers & NEWCRIT agree & NewLean proved \\
240 & 96 & $[2,2,6,18]$ & 222 & 18 & \texttt{e83a26da6e68} & release 1.12, dataset v1.8 & release 1.12 gate & none \\
240 & 96 & $[2,6,36]$ & 222 & 18 & \texttt{4a432fc20e1b} & release 1.12, dataset v1.8 & release 1.12 gate & none \\
240 & 96 & $[2,6,6,6]$ & 222 & 18 & \texttt{df4b6a16670a} & release 1.12, dataset v1.8 & release 1.12 gate & none \\
240 & 96 & $[6,6,12]$ & 222 & 18 & \texttt{fba39ff7c72d} & release 1.12, dataset v1.8 & release 1.12 gate & none \\
\bottomrule\end{tabular}
\end{table}

\begin{table}[ht]\centering\scriptsize\setlength{\tabcolsep}{3pt}
\caption{Signed difference sets of order 288 with $n=144$ (lane N144). Every Lean row theorem in this table has its statement audited as pass by lane LAUDIT13.}\label{tab:288}
\begin{tabular}{rrlrrllll}\toprule
$k$ & $\lambda$ & group & $|P|$ & $|N|$ & SHA256 (first 12) & lane, method & second check & Lean \\\midrule
168 & 24 & $[2,12,12]$ & 126 & 42 & \texttt{2de12a34d07f} & N144, edges & main, HEX-432 pass & LEAN8 proved \\
168 & 24 & $[2,2,2,6,6]$ & 126 & 42 & \texttt{9cc2d477fc2e} & N144, mixed fibres & main, HEX-432 pass & LEAN8 proved \\
168 & 24 & $[2,2,6,12]$ & 126 & 42 & \texttt{647216299138} & N144, mixed fibres & main, HEX-432 pass & LEAN8 proved \\
184 & 40 & $[2,12,12]$ & 146 & 38 & \texttt{e5f732e49cde} & N144, edges & main, HEX-432 pass & LEAN8 proved \\
184 & 40 & $[2,2,2,6,6]$ & 146 & 38 & \texttt{25f7bfe44be4} & N144, split edges & main, HEX-432 pass & LEAN8 proved \\
184 & 40 & $[2,2,6,12]$ & 146 & 38 & \texttt{fd354776907b} & N144, mixed fibres & main, HEX-432 pass & LEAN8 proved \\
\bottomrule\end{tabular}
\end{table}

\begin{table}[ht]\centering\scriptsize\setlength{\tabcolsep}{3pt}
\caption{Signed difference sets of order 384 with $n=64$ (lane S384B). Every Lean row theorem in this table has its statement audited as pass by lane LAUDIT13.}\label{tab:384}
\begin{tabular}{rrlrrllll}\toprule
$k$ & $\lambda$ & group & $|P|$ & $|N|$ & SHA256 (first 12) & lane, method & second check & Lean \\\midrule
68 & 4 & $[2,4,4,12]$ & 54 & 14 & \texttt{a39aa2af9631} & S384B, lift $1-E$ & main, HEX-432 pass & LEAN8 proved \\
72 & 8 & $[2,2,2,4,12]$ & 64 & 8 & \texttt{7b4ad0bd422f} & S384B, lift $1-E$ & main, HEX-432 pass & LEAN8 proved \\
\bottomrule\end{tabular}
\end{table}

\begin{table}[ht]\centering\scriptsize\setlength{\tabcolsep}{3pt}
\caption{Signed difference sets on $C_7^3$. Every Lean row theorem in this table has its statement audited as pass by lane LAUDIT13.}\label{tab:343}
\begin{tabular}{rrlrrllll}\toprule
$k$ & $\lambda$ & group & $|P|$ & $|N|$ & SHA256 (first 12) & lane, method & second check & Lean \\\midrule
112 & 14 & $[7,7,7]$ & 91 & 21 & \texttt{ce217109cc67} & XCOVER, plane menu T0 & NEWCRIT agree & NewLean proved \\
139 & 41 & $[7,7,7]$ & 129 & 10 & \texttt{94681d8255f8} & XCOVER, plane menu T1 & NEWCRIT agree & NewLean proved \\
144 & 46 & $[7,7,7]$ & 135 & 9 & \texttt{44e47cd497ff} & XCOVER, plane menu T1 & NEWCRIT agree & NewLean proved \\
180 & 82 & $[7,7,7]$ & 174 & 6 & \texttt{b39214a86c9d} & XCOVER, plane menu T0 & NEWCRIT agree & NewLean proved \\
187 & 89 & $[7,7,7]$ & 181 & 6 & \texttt{abb20f9ebcc0} & XCOVER, plane menu T0 & NEWCRIT agree & NewLean proved \\
235 & 137 & $[7,7,7]$ & 226 & 9 & \texttt{9bb90995b775} & XCOVER, plane menu T1 & NEWCRIT agree & NewLean proved \\
244 & 146 & $[7,7,7]$ & 234 & 10 & \texttt{4df1f9ab67e2} & XCOVER, plane menu R1 & NEWCRIT agree & NewLean proved \\
232 & 36 & $[7,7,7]$ & 172 & 60 & \texttt{fe5110cbdccf} & X343, doubling fixed & NEWCRIT2 agree & NewLean2 proved \\
271 & 75 & $[7,7,7]$ & 216 & 55 & \texttt{f989e529a714} & X343, paired normals & NEWCRIT2 agree & NewLean2 proved \\
\bottomrule\end{tabular}
\end{table}

\begin{table}[ht]\centering\scriptsize
\caption{Exclusions treated in Section~\ref{sec:excl}. Lane EXCRIT checked the halving reduction with its own program (\texttt{b\_half.py}).}\label{tab:excl}
\begin{tabular}{lp{3.3cm}p{3.3cm}p{2.4cm}}\toprule
row & lane, method & second check & Lean \\\midrule
$\mathrm{SDS(324,263,182,[3,3,3,12])}$ & XCOVER, one owner, exact cover & NEWCRIT agree & NewLean blocked \\
$\mathrm{SDS(324,263,182,[3,3,6,6])}$ & XCOVER, one owner, exact cover & NEWCRIT agree & NewLean blocked \\
$\mathrm{SDS(343,180,8,[7,7,7])}$ & X343, plane margins, point range & NEWCRIT2 agree & NewLean2 blocked \\
$\mathrm{SDS(343,196,80,[7,7,7])}$ & X343, plane margins, integral lift & NEWCRIT2 agree & NewLean2 blocked \\
$\mathrm{SDS(343,207,91,[7,7,7])}$ & X343, plane margins, integral lift & NEWCRIT2 agree & NewLean2 blocked \\
$\mathrm{SDS(343,256,24,[7,7,7])}$ & X343, plane margins, integral lift & NEWCRIT2 agree & NewLean2 blocked \\
$\mathrm{SDS(343,304,206,[7,7,7])}$ & XCOVER, dense slices, $u=11$ & NEWCRIT agree & NewLean blocked \\
$\mathrm{SDS(343,315,217,[7,7,7])}$ & XCOVER, dense slices, $u=10$ & NEWCRIT agree & NewLean blocked \\
$\mathrm{SDS(486,436,112,[9,54])}$ & SMOOTH, halving to order 243 & NEWCRIT2 agree; EXCRIT agrees & NewLean2 reduction proved \\
\bottomrule\end{tabular}
\end{table}
% end inlined generated/tables.tex

\section{The sets of order 288}\label{sec:288}

\begin{theorem}\label{thm:288}
$\SDS(288,168,24)$ and $\SDS(288,184,40)$ exist in each of $[2,12,12]=C_4^2\times C_3\times C_6$,
$[2,2,2,6,6]=C_2^4\times C_3\times C_6$ and $[2,2,6,12]=C_2^2\times C_4\times C_3\times C_6$.
\end{theorem}

\status{Proof by the six explicit words of Table~\ref{tab:288} (lane N144~\cite{LaneN144}), each
checked by exact integer correlation: by N144's \texttt{run.py --check} (all ordered signed pairs;
rerun by this lane, pass), by a separately written program of the project's main
session~\cite{MainChecks} (pass), by \texttt{tables.py}, and by a program written from the
definition alone by a fresh machine reviewer that saw only the group, the parameters and the word
(lane HEX-432~\cite{LaneHEX}, pass). Lean~4 kernel proofs of all six (lane LEAN8~\cite{LaneLEANeight}),
whose statements LAUDIT13~\cite{LaneLAUDIT} audits as pass. No critic lane has reread the
construction. The layouts that produced the words (Theorems~\ref{thm:mixed} and~\ref{thm:edges}) are
argued in the text; the stored words were not decomposed back into their pieces for this draft, so
the existence claim rests on the correlation checks alone.}

\begin{proof}
Table~\ref{tab:288} lists a word for each of the six pairs, and each passes the checks above.
\end{proof}

The words come from Section~\ref{sec:cons} with $Y=C_3\times C_6$, $q=18$ and $m=3$, so
$v=288$ and $n=144$. For $k=168$, $\lambda=24$ and $s=84$, so $p=21=18+3$ and by
Lemma~\ref{lem:principal}(i) the principal word is $1+f$ with $f$ flat of sum $3$. For $k=184$,
$\lambda=40$ and $s=108$, so $p=27=2\cdot18-9$; here the principal word is $2-g$ where $g$ has sum
$9$ and nonprincipal transforms of modulus $3$, that is (Lemma~\ref{lem:principal}(ii)) squared
length $13$ and autocorrelation $4$ at every nonzero shift. N144 enumerated $4{,}050$ integral flat
words of sum $3$ on $Y$, of which $2{,}808$ are ternary. On $[2,12,12]$ both words use
Theorem~\ref{thm:edges} with $X=C_4^2$; on $[2,2,2,6,6]$ the $k=168$ word uses
Theorem~\ref{thm:mixed} and the $k=184$ word Theorem~\ref{thm:edges} with $X=C_2^4$; on
$[2,2,6,12]$ both use the carried form of Theorem~\ref{thm:mixed}. The group $Y$ has even order, so
$X$ and $Y$ are not coprime; the proofs do not need that.

The release~1.12 register~\cite{Dataset112} records, at $(288,168,24)$, sets on $[12,24]$,
$[2,6,24]$ and $[6,48]$ and no set on six other groups, and leaves $[2,2,72]$ and
$[4,72]$ open; at $(288,184,40)$ it records no set on eight groups and leaves $[12,24]$, $[2,6,24]$
and $[6,48]$ open (credits in Section~\ref{sec:credit}). For the three remaining open groups at
$(288,184,40)$ and the two at $(288,168,24)$ a split $X\times Y$ with $|X|=16$ of exponent dividing
$4$ does not exist, so Section~\ref{sec:cons} does not apply as stated.

\section{The sets of order 384}\label{sec:384}

\begin{theorem}\label{thm:384}
$\SDS(384,68,4)$ exists in $[2,4,4,12]=C_2\times C_4^2\times C_{12}$, and $\SDS(384,72,8)$ exists in
$[2,2,2,4,12]=C_2^3\times C_4\times C_{12}$.
\end{theorem}

\status{Proof by the two explicit words of Table~\ref{tab:384} (lane S384B~\cite{LaneS384B}),
checked by exact integer correlation by S384B's \texttt{check.py} (rerun by this lane, pass; it
also checks the quotient homomorphism and that the fibre sums are $1-E$ on all $192$ cosets), by a
separately written program of the main session~\cite{MainChecks} (pass) and by
\texttt{tables.py}, and by the definition-only program of lane HEX-432~\cite{LaneHEX} (pass).
Lean~4 kernel proofs of both (LEAN8~\cite{LaneLEANeight}), statements audited as pass by
LAUDIT13~\cite{LaneLAUDIT}. No critic lane has reread the construction.
Proposition~\ref{prop:lift} is argued in the text; condition (b) for these words was found by an
integer program and is checked only through the correlation of the final words.}

\begin{proof}
Table~\ref{tab:384} lists both words; each passes the checks above.
\end{proof}

Both words are lifts in the sense of Proposition~\ref{prop:lift} with $Q=[2,2,4,12]$, $n=64$ and
$U=1-E$, where $E$ is a release~1.12 word of order $192$ and norm $64$.
For $(68,4)$, $E$ is the release word for $\SDS(192,184,120,[2,2,4,12])$, with $168$ entries $+1$,
$16$ entries $-1$ and $8$ zeros, so $s_E=152$ and $U$ has total $40$; indeed
$40^2=68+383\cdot4$. The extension is not split: the kernel element $z$ is twice the lift of each
of the two $C_2$ generators of $Q$, which turns $C_2^2\times C_4^2\times C_3$ into
$C_2\times C_4^3\times C_3=[2,4,4,12]$. The lift puts $(1,1)$ on the $16$ fibres with $E=-1$, one
$+1$ on the $8$ fibres with $E=0$, and $14$ opposite pairs on fibres with $E=1$: weight
$32+8+28=68$, with $54$ positive and $14$ negative entries.
For $(72,8)$, $E$ is the release word for $\SDS(192,160,96,[2,2,4,12])$, with $s_E=136$ and $32$
zeros and $12$ entries $-1$; $U$ has total $56$, and $56^2=72+383\cdot8$. The extension is split,
$G=Q\times C_2=[2,2,2,4,12]$, and the lift has $8$ opposite pairs: weight $24+32+16=72$, with $64$
positive and $8$ negative entries.

S384B ran this lift on $125$ combinations of source word and extension that pass the arithmetic
screen, for $12$ of the $74$ open rows of order $384$ it considered; $87$ integer programs were
infeasible within the modelled family, $36$ hit their caps and two returned these words. None of
this decides any other row.

\section{The sets on \texorpdfstring{$C_7^3$}{C7 x C7 x C7}}\label{sec:343}

Let $G=\F_7^3$. For each of the $57$ projective normals $a$ (first nonzero coordinate $1$) and
$t\in\F_7$ put $p_a(t)=\sum_{a\cdot x=t}d(x)$.

\begin{lemma}[plane margins]\label{lem:margins}
Let $d$ be an $\SDS(343,k,\lambda)$ in $\F_7^3$, $n=k-\lambda$, $S=\sum d$. Then
$\sum_tp_a(t)p_a(t+h)=49\lambda+n[h=0]$ for every $a$, and
$49\,d(x)=\sum_ap_a(a\cdot x)-8S$ for every $x$.
\end{lemma}

\begin{proof}
The first sum is $\sum_{a\cdot z=h}C_d(z)$ over $49$ vectors $z$, of which $z=0$ occurs only for
$h=0$. For the second, $x$ lies on all $57$ planes $a\cdot y=a\cdot x$, and any $y\ne x$ on the
$8$ normals orthogonal to $y-x$; so the sum is $57d(x)+8(S-d(x))$.
\end{proof}

\begin{lemma}[menu at $n=98$]\label{lem:menu}
If $n=98$, then $7\mid S$, and with $u=S/7$ each centred margin $p_a-u$ is one of the $28$ vectors
$z\mapsto e\,(7[d'(z-j)\in\{0,1,2,4\}]-4)$ with $e,d'\in\{\pm1\}$, $j\in\F_7$.
\end{lemma}

\begin{proof}
$S^2=98+343\lambda$ gives $7\mid S$. By Lemma~\ref{lem:margins}, $c=p_a-u$ has sum $0$ and
autocorrelation $98[h=0]-14$. The integer vectors with these properties were enumerated
exhaustively (XCOVER \texttt{f7.py}, NEWCRIT, and once more for this draft); there are exactly
the $28$ displayed.
\end{proof}

\begin{theorem}\label{thm:343}
$\SDS(343,k,\lambda)$ exists in $C_7^3$ for $(k,\lambda)=(112,14)$, $(139,41)$, $(144,46)$,
$(180,82)$, $(187,89)$, $(235,137)$, $(244,146)$ (all $n=98$), and $(232,36)$, $(271,75)$ ($n=196$).
\end{theorem}

\status{Proof by the nine words of Table~\ref{tab:343}, checked by exact integer correlation. The
seven $n=98$ words: NEWCRIT agrees, Lean kernel proofs (NEWLEAN~\cite{LaneNEWLEAN}). The two
$n=196$ words: NEWCRIT2 agrees; Lean kernel proofs (NEWLEAN2). LAUDIT13~\cite{LaneLAUDIT} audits
the statements of all nine Lean proofs as pass.}

The $n=98$ words were found by XCOVER~\cite{LaneXCOVER}: choose a menu vector for each normal, so
that by Lemma~\ref{lem:margins} the inversion numerator is $u-4E+7\sum_ae_a[\text{$x$ on the menu
set of $a$}]$ with $E=\sum e_a$, and impose divisibility by $49$ through the vanishing of the
coefficients of a polynomial of degree $6$ over $\F_7$, under an assumed diagonal symmetry. The two
$n=196$ words (X343~\cite{LaneX343}) use offsets $j=0$ for every normal, which makes them
invariant under $x\mapsto2x$; the word for $k=271$ is also invariant under $(x,y,z)\mapsto(-x,y,z)$.
These symmetries are search devices only.

The release~1.12 register records no set for each of these nine parameter sets on $C_{343}$ and on
$C_7\times C_{49}$ (credits in Section~\ref{sec:credit}). Assuming those entries, $C_7^3$ is the only
abelian group of order $343$ carrying them.

\section{Exclusions}\label{sec:excl}

\subsection{Order 324}
Let $G=\F_3^4\times L$ with $|L|=4$; by the Chinese remainder theorem this covers $[3,3,3,12]$
($L=C_4$) and $[3,3,6,6]$ ($L=C_2^2$). Suppose $d$ is an $\SDS(324,263,182)$ in $G$; negating if
needed, $s=243$.

\begin{lemma}[layer sums]\label{lem:324sums}
The layer sums $S_\ell=\sum_xd(x,\ell)$, $\ell\in L$, are a permutation of $(54,63,63,63)$.
\end{lemma}

\begin{proof}
Projecting the correlation to $L$ gives $\sum_\ell S_\ell S_{\ell+m}=14742+81[m=0]$, so $\sum
S_\ell=243$, $\sum S_\ell^2=14823$ and $\sum(4S_\ell-243)^2=972$. The four numbers $4S_\ell-243$ are
$\equiv1\pmod4$, sum to $0$, and have square sum $972$; the solutions are the permutations of
$(-27,9,9,9)$, $(-23,1,1,21)$, $(-15,-11,1,25)$, $(-15,-15,9,21)$, and only the first satisfies the
correlation for $m\ne0$, in either group law (checked by direct enumeration).
\end{proof}

\begin{lemma}[one owner]\label{lem:owner}
For each nonzero $a\in\F_3^4$ let $v_\ell=\sum_xd(x,\ell)\omega^{a\cdot x}$, $\omega=\zeta_3$. Then
exactly one $v_\ell$ is nonzero, and it equals $9$ times a unit $\pm\omega^j$.
\end{lemma}

\begin{proof}
In $\Z[\omega][L]$ let $V=\sum_\ell v_\ell\,\ell$ and $V^*=\sum_\ell\ol{v_\ell}\,(-\ell)$. For each
character $\psi$ of $L$, $\psi(V)$ is a nonprincipal transform of $d$, so $\psi(VV^*)=81$ and
$VV^*=81\cdot[0]$. Reduce modulo $\pi=1-\omega$; then $W=V\bmod\pi\in\F_3[L]$ satisfies
$WW^{(-1)}=0$. Over $\F_9$ every character $\psi$ of $L$ exists and $\psi(W^{(-1)})=\psi(W)^3$ (the
inverse of a fourth root of unity is its cube, and Frobenius fixes $\F_3$). So $\psi(W)^4=0$ for
all $\psi$, and $W=0$ since $4$ is invertible mod $3$. Hence $\pi\mid V$ and
$(V/\pi)(V/\pi)^*=27\cdot[0]$, as $\pi\ol\pi=3$. Repeating four times, $V/\pi^4$ is integral with
$(V/\pi^4)(V/\pi^4)^*=[0]$, so $\sum_\ell|v_\ell/\pi^4|^2=1$; one entry is a unit and the others vanish.
As $\pi^4=9\omega^2$, the claim follows.
\end{proof}

Each of the $40$ points of $PG(3,3)$ (pairs $\pm a$) therefore has one owner layer. Inversion on
$\F_3^4$ gives, for the layer with sum $9t$ and its $m$ owned points with signs $e$ and offsets $j$,
\[9\,d(x,\ell)=t-\textstyle\sum e+3\sum e\,[a\cdot x=j],\qquad\sum_xd(x,\ell)^2=t^2+2m,\]
so $7\le m\le16$ for $t=7$ and $9\le m\le22$ for $t=6$.

\begin{claim}[computer-assisted]\label{cl:324}
No partition of the $40$ points of $PG(3,3)$ into one realizable mask for $t=6$ and three for $t=7$
exists. Hence $\SDS(324,263,182)$ exists in neither $[3,3,3,12]$ nor $[3,3,6,6]$.
\end{claim}

\status{XCOVER (enumeration of realizable masks up to $GL(4,3)$, an exact-cover model and a second
program \texttt{replay.cpp} that exchanges the roles of the layers) and, independently, NEWCRIT
(\texttt{ternary.cpp}, written without reading the producer programs) find zero covers; the closed
families have $12480$, $5265$ and $9360$ masks of sizes $7$, $8$, $10$ for $t=7$. The completeness of
the orbit and parity enumerations is argued in the lane records, not here. Lean: blocked at the
reduction. No human check.}

\subsection{\texorpdfstring{Order 343, $n=98$: $(304,206)$ and $(315,217)$}{Order 343, n=98: (304,206) and (315,217)}}
Take the positive total ($S=266$ and $273$) and $g=1-d$, with values in $\{0,1,2\}$, mass $7u$ with
$u=11$ and $10$, and $19$ and $21$ doubles. Its centred margins are still menu vectors.

\begin{lemma}[sign structure]\label{lem:signs}
Write the margin of $g$ at normal $a$ as $u+e_a(7I_a-4)$. For each projective line of normals let
$E$ be the sum of its eight $e_a$. Then $E\in\{-8,6\}$ for $u=10$ and $E\in\{8,-6\}$ for $u=11$,
and the normals with $e_a=-1$ (for $u=10$) or $e_a=+1$ (for $u=11$) form either all $57$ normals or
exactly one line.
\end{lemma}

\begin{proof}
Project onto the two coordinates dual to the line. Adding the eight margins through a cell counts
the cell eight times and every other point once, so the cell mass is $(u-4E)/7+\sum e_aI_a$, and
$7\mid u-4E$ with $E$ even and $|E|\le8$ gives the two values. So the marked normals meet every
line in one or eight points; they are closed under joins and meet every line, so they form a line
or the plane.
\end{proof}

\begin{claim}[computer-assisted]\label{cl:dense}
$\SDS(343,315,217)$ and $\SDS(343,304,206)$ do not exist in $C_7^3$.
\end{claim}

\status{XCOVER reduces to two low-margin slices in a direction chosen by an averaging bound on
doubles, enumerates them up to affine equivalence and matches eight projected views; two programs
(\texttt{planes.cpp}, \texttt{pencil.cpp}) reach $14313$ and $649$ tuples for $u=10$ and
$15045957$ and $2069579902$ for $u=11$, with no survivor. NEWCRIT (\texttt{dense.cpp}) reaches the
same four tuple counts and no survivor. Lean: blocked at the reduction. No human check.}

\subsection{\texorpdfstring{Order 343: $(180,8)$, $(196,80)$, $(207,91)$, $(256,24)$}{Order 343: (180,8), (196,80), (207,91), (256,24)}}
Here $n=172$, $116$, $116$, $232$ is prime to $7$, and $S=54$, $166$, $-177$, $92$. Translate $d$
so that $\sum_xx\,d(x)=0$ in $\F_7^3$ ($S$ is a unit mod $7$). Put
$v_a=p_a-\lfloor S/7\rfloor$, $[t]=t^7\bmod49$, and over $\F_7$
\[C(a)=\textstyle\sum_tt^3v_a(t),\quad Q(a)=\sum_tt^5v_a(t),\quad W(a)=\frac17\sum_t[t]v_a(t)\bmod7.\]

\begin{lemma}\label{lem:quintic}
$C$ and $Q$ are homogeneous forms of degrees $3$ and $5$ in $a$, $W$ is well defined, and
$\sum_aW(a)H(a)=0$ for every quintic form $H$ on $\F_7^3$.
\end{lemma}

\begin{proof}
$\sum_tt^mv_a(t)=\sum_x(a\cdot x)^md(x)$ modulo $7$ for $m=3,5$, since $\sum_tt^m=0$ in $\F_7$. The
first moment vanishes, so $\sum_t[t]v_a(t)\equiv\sum_tt\,v_a(t)\equiv0\pmod7$. For fixed $x$,
multiply $49d(bx)=\sum_ap_a(b\,a\cdot x)-8S$ by $[b]$ and sum over $b\in\F_7^*$ modulo $49$; the
lifts $[b]$ are the sixth roots of unity mod $49$ and sum to zero. A normal with $u=a\cdot x\ne0$
contributes $[u]^{-1}\sum_t[t]p_a(t)\equiv7W(a)[u]^{-1}$, and one with $a\cdot x=0$ contributes $0$.
Dividing by $7$, $\sum_aW(a)(a\cdot x)^5=0$ on $\F_7^3$ (as $u^{-1}=u^5$). This polynomial has degree
below $7$ in each variable, so it is zero, and its coefficients, multiples of
$\sum_aW(a)a^\alpha$ by units, vanish. Rescaling a normal by $c$ multiplies $W$ by $c$ and $H$ by
$c^5$, so the statement does not depend on representatives.
\end{proof}

\begin{claim}[computer-assisted]\label{cl:x343}
$\SDS(343,180,8)$, $\SDS(343,196,80)$, $\SDS(343,207,91)$ and $\SDS(343,256,24)$ do not exist in
$C_7^3$.
\end{claim}

\status{X343~\cite{LaneX343} enumerates the centred margin menus, the $98$ classes of cubic forms
under $GL(3,7)$, all quintic profiles compatible with Lemma~\ref{lem:quintic} along the eight lines
through a centre, and then solves for integral words; no word survives. For $(207,91)$ the
computation is that of $(196,80)$ with every numerator shifted by $-49$. NEWCRIT2 replayed the
completion counts and agrees. Lean: blocked at the enumerations (NEWLEAN2). No human check.}

The neighbouring row $\SDS(343,292,96)$ remains open: X343 excludes only words fixed by $x\mapsto2x$.

\subsection{\texorpdfstring{Order 486: $(436,112)$ on $C_9\times C_{54}$}{Order 486: (436,112) on C9 x C54}}

\begin{theorem}\label{thm:486}
If $\SDS(243,137,56)$ does not exist in $C_9\times C_{27}$, then $\SDS(486,436,112)$ does not exist
in $C_9\times C_{54}$.
\end{theorem}

\status{Proof below, from SMOOTH~\cite{LaneSMOOTH} (HALF.md). The hypothesis is the order-$243$
exclusion of release~1.12, a computer-assisted result. NEWCRIT2 agrees. Lane EXCRIT~\cite{LaneEXCRIT}
re-derived the halving by hand and wrote its own check (\texttt{b\_half.py}: the congruences, the
total and weight of $U$, 33 positive and 11 negative controls); it agrees, conditional on the
order-$243$ exclusion, whose enumeration it did not rerun. Lean: the halving
step has a kernel proof (NEWLEAN2, \texttt{NewLean.Half.reduction}); the order-$243$ exclusion is
not formalised. No human check.}

\begin{proof}
Write $C_9\times C_{54}=C_2\times P$ with $P=C_9\times C_{27}$, and let $A,B\in\Z[P]$ be the two
layers of a putative $d$, negated so that $s=234$ ($234^2=436+485\cdot112$). Put $T=A+B$, with
coefficients in $\{-2,\dots,2\}$. Projecting $dd^{(-1)}=324+112\,G$ to $P$ gives
$TT^{(-1)}=324+224\,J$, $J=\sum_{g\in P}g$. In $\F_2[P]$ this reads $TT^{(-1)}=0$, and $T^{2^j}=T^{(2^j)}$ by
Frobenius. As $2^9\equiv-1\pmod{27}$, $T^{(-1)}=T^{2^9}$, so $T^{513}=0$; as $2^{18}\equiv1$,
$T=T^{2^{18}}=0$. So $T$ is even, $U=T/2$ is ternary with $UU^{(-1)}=81+56J$ and weight $137$: an
$\SDS(243,137,56)$ in $P$.
\end{proof}

\begin{corollary}
Assuming the order-$243$ exclusion, $\SDS(486,436,112)$ does not exist in $C_9\times C_{54}$.
\end{corollary}

The same halving appears earlier as item C26 of solverz~\cite{SolverzC26} and in Theorem~1.3(ii) of
the project supplement~\cite{Supplement}; see Section~\ref{sec:credit}.

\section{What was done by machine, and what no human has checked}\label{sec:ai}

All searches, programs, proofs and this text were produced by AI systems in lanes of the project
repository. The lanes LSEARCH, S432, XCOVER, X343, SMOOTH, N144, CARRYX, S384B, PA288, NEWCRIT,
NEWCRIT2, NEWLEAN, NEWLEAN2 and BSNOTE ran as Codex agents on OpenAI GPT-6 models (GPT-6.2 for
S384B, NEWLEAN and NEWLEAN2), as their intake notes record. The main-session program checks, the
lanes EXCRIT, LEAN8, LAUDIT13 and HEX-432, and this draft were produced by Claude models (Anthropic); the drafting
lanes wrote the proofs of Sections~\ref{sec:def}--\ref{sec:excl} from the lane records, checked
each proof line by line, and ran \texttt{tables.py} and the lane replays named below. The owner of
the project directed the lanes. No human has read any proof, program or certificate.

The lane records cited as ``Lane \ldots'' are folders of the project repository, which is not
public. Public copies of the result files of LSEARCH, S432, XCOVER, X343, N144, S384B and PA288,
and of the critic reports of NEWCRIT and NEWCRIT2, are in the folder
\texttt{evidence/admitted-v1.13/gpt-land/} of dataset version~1.15~\cite{Dataset115}; the other
lane records, including the Lean files of NEWLEAN, NEWLEAN2 and LEAN8, are not public at this
deposit (dataset~1.15 carries Lean set theorems from a separate formalization for four of the
order-$432$ rows). The sets do not depend on any of them: \texttt{anc/tables.py} and
\texttt{anc/check\_rows.py} recheck every set row of this paper from the definition. The Lean
proofs named below are an additional check that a reader cannot rerun from this deposit.

What has been checked, and how:
\begin{itemize}
\item Every one of the $47$ set rows: exact integer correlation at every shift, by the finding lane
and by \texttt{tables.py}, which also rejects a copy with one sign flipped. For this draft the lane
replays \texttt{N144/run.py --check}, \texttt{S384B/check.py --check} and
\texttt{CARRYX/theory.py --check} were rerun and pass.
\item The 13 LSEARCH and XCOVER words and the four XCOVER exclusions: an independent machine critic
(NEWCRIT), which wrote its own programs from the written arguments. The 13 words have Lean~4 kernel
proofs with only the standard axioms (NEWLEAN); the four exclusions are blocked in Lean at the
mathematical reduction.
\item The 20 S432 words, the two X343 words, the four X343 exclusions, the order-486 reduction and
the special cases of Corollaries~\ref{cor:digits}, \ref{cor:carry2}, Theorem~\ref{thm:split} and
Theorems~\ref{thm:mixed}, \ref{thm:edges} at $|Y|=27$: lane NEWCRIT2, which wrote its own programs,
counted all 9,326 shifts of the 22 words, replayed the order-343 completion counts and checked the
transfer arguments; it agrees. The 22 words have Lean~4 kernel proofs (NEWLEAN2).
\item The six order-288 words and the two order-384 words: a separately written program of the
main session~\cite{MainChecks} (numpy autocorrelation; it also confirms that each row is Open in
release~1.12); a program written from the definition alone by a fresh machine reviewer shown only
the group, the parameters and the word (HEX-432~\cite{LaneHEX}); Lean~4 kernel proofs with only
the standard axioms (LEAN8~\cite{LaneLEANeight}). No critic lane has reread their constructions.
\item The order-486 halving: also lane EXCRIT~\cite{LaneEXCRIT} (derivation reread by hand and own
program; agrees).
\item Lean statements: lane LAUDIT13~\cite{LaneLAUDIT}, a cross-family reviewer, audited the
statements of the 43 Lean row theorems (35 of NEWLEAN and NEWLEAN2, 8 of LEAN8) against the row
keys and the source words; all 43 pass. It does not cover the order-486 reduction.
\item The general statements of Sections~\ref{sec:transfer}--\ref{sec:lift}: a cold reading by a
fresh machine referee that had not seen the drafting notes (HEX-432~\cite{LaneHEX}). It found
all five general results correct, with low-severity remarks only (notation, wording, one sign
typo), and found no failure in its own exhaustive and random tests of Theorems~\ref{thm:split},
\ref{thm:mixed} and~\ref{thm:edges} on small groups.
\end{itemize}
Gaps: Theorem~\ref{thm:twist}, the general forms of Theorems~\ref{thm:split}, \ref{thm:mixed},
\ref{thm:edges} and Proposition~\ref{prop:lift} have no check other than machine readings (the
drafting model and the HEX-432 referee) and CARRYX's numerical tests. Claims~\ref{cl:324}, \ref{cl:dense}
and~\ref{cl:x343} rest on the completeness of symmetry reductions and enumerations that are argued
in the lane records but not reproduced here, and on the programs. Theorem~\ref{thm:486} rests on a
computer-assisted exclusion at order $243$. Corollary~\ref{cor:432} and the remark after
Theorem~\ref{thm:343} rest on release entries not reproved here.

\section{Earlier work and credits}\label{sec:credit}

Credits follow the release~1.12 register~\cite{Dataset112} and the bounded searches of NEWCRIT and
NEWCRIT2 (Gordon's table, solverz, the arXiv and OpenAlex indexes, the ``Is it solved?'' journal),
which found no earlier public decision of any row in Tables~\ref{tab:432}--\ref{tab:excl} other than
as noted below, and the row searches of PA288~\cite{LanePAtwo} (order $288$) and
S384B~\cite{LaneS384B} (PRIOR-ART.md, order $384$), which found none for those eight rows. These
searches cannot exclude unindexed records.

\begin{itemize}
\item Definitions and the spectral criterion: Gordon~\cite{Gordon2023}; the nonprincipal character
condition also in He, Chen and Ge~\cite[Lemma~2.2]{HeChenGe2024}. He and Wu~\cite{HeWu2026} give
further nonexistence results; NEWCRIT2 found that their criteria do not decide these rows.
\item Self-conjugacy and the root-of-unity step: Turyn~\cite{Turyn1965}.
\item Disjoint spectral pieces: Davis and Jedwab~\cite{DavisJedwab1997}, Arasu and
Hollon~\cite{ArasuHollon2013}, Arasu and Dillon~\cite{ArasuDillon1999} (not read; credited through the
two previous sources and~\cite{LeungSchmidt2018}), Leung and Schmidt~\cite{LeungSchmidt2018}.
\item Folding (Theorem~\ref{thm:split} and Corollary~\ref{cor:auto}): Hagita and
Schmidt~\cite[Definition~4.4, Theorems~4.5 and~4.6]{HagitaSchmidt2001}, published in 2001, whose
folding theorem contains Theorem~\ref{thm:split} for every $b\ge1$ (Remark~\ref{rem:hs}). The first
version of this note (Hexagon 2612.05702v1) did not cite that paper and presented the theorem as
its own; the Hexagon moderator pointed out the relation, and this version corrects the
attribution. Within the project, Theorem~\ref{thm:split} with $b=1$, applied repeatedly, appeared as
Theorem~1.4 (Theorem~T) of the supplement of 7 December 2026~\cite{Supplement}, which also records
that the hypothesis on $X$ is needed ($\SDS(256,70,6)$ has a set on $[2,4,32]$ and none on
$[2,2,2,32]$), and the case $b\ge2$ in lane CARRYX~\cite{LaneCARRYX}, 15 December 2026; both are
later rederivations of a case of the 2001 theorem. The supplement states that it found no earlier
source for Theorem~T; that statement is superseded by this credit.
\item Changing one carry (Theorem~\ref{thm:twist} and Corollaries~\ref{cor:digits}
and~\ref{cor:carry2}): lane CARRYX~\cite{LaneCARRYX}, 15 December 2026. The partial homomorphy of
foldings~\cite[Lemma~4.1]{HagitaSchmidt2001} and the vanishing of all but one coset
sum~\cite[Lemma~4.2]{HagitaSchmidt2001} are the antecedents of the method. No search for an earlier
statement of the exact criterion was made.
\item Walsh layouts: S432~\cite{LaneS432} (order $432$) and N144~\cite{LaneN144} (general $Y$,
$C_2^4$ edges), 15 December 2026.
\item Order $288$: the register~\cite{Dataset112} credits the sets at $(288,168,24)$ on $[12,24]$,
$[2,6,24]$, $[6,48]$ and the no-set entry on $[2,144]$ to this project first (dataset version~1.0,
25 November 2026; solverz also public for $[2,144]$ from 30 November to 4 December), and the
no-set entries on the other five groups to solverz~\cite{Solverz} (public between 22 October and
19 November 2026). At $(288,184,40)$ all eight no-set entries are credited first to solverz, and
seven of them are also public in Stapleton's deposit of 8 December 2026~\cite{Stapleton2}. Gordon's
table (version~3.0~\cite{GordonTable}) and the solverz census list the six rows of
Theorem~\ref{thm:288} as open; PA288 and HEX-432~\cite{LaneHEX} found no public decision of them.
The N144 words are dated 15 December 2026 and were first public in the project's dataset
version~1.13 (Zenodo, 15 December 2026).
\item Order $384$: the source words $E$ (on $[2,2,4,12]$ at $(192,184,120)$ and $(192,160,96)$) are
credited to this project first (dataset version~1.0, 25 November 2026), the first with solverz
also public from 30 November to 4 December. At $(384,68,4)$ and $(384,72,8)$ the register credits
sets on $[2,2,2,2,2,12]$ and $[2,2,2,2,2,2,6]$ to this project first (25 November 2026, solverz also
public from 30 November to 4 December), no-set entries row by row to solverz or to this project,
and records Stapleton~\cite{Stapleton2} as also public for three of them. Both rows of
Theorem~\ref{thm:384} are open in Gordon's table (version~3.0) and the solverz census; S384B and
HEX-432 found no public decision of them. The S384B words are dated 15 December 2026 and were first
public in dataset version~1.13.
\item Stapleton's deposit of 8 December 2026~\cite{Stapleton2} is recorded in the register as also
public for further no-set entries on sibling groups at orders $324$, $343$ (cyclic group only),
$432$ and $486$ at the parameters of this paper; none is on a group for which this paper gives a set
or an exclusion. Stapleton's earlier deposit~\cite{Stapleton1} (2 December 2026) concerns orders $48$ and
$64$ only. The Zenodo deposit of the solverz results~\cite{SchneiderZenodo} (version 1.1, 15
December 2026) was compared row by row through its \texttt{cases.csv}: it decides none of the rows
of Tables~\ref{tab:432}--\ref{tab:excl}. A search of arXiv and of the public listing of Hexagon on
19 December 2026 found no other record of these rows.
\item Order $432$, $k=240$: the four words on $[2,2,6,18]$, $[2,6,36]$, $[2,6,6,6]$, $[6,6,12]$ are
credited to this project first on 10 December 2026 (dataset version~1.8). The $45$ exclusions used
in Corollary~\ref{cor:432}: $42$ are credited first to solverz~\cite{Solverz} (public between 22
October and 19 November 2026), three ($k=240$ on $[2,216]$, $[3,6,24]$, $[6,72]$) to this project
first on 25 November 2026, with solverz also public from 30 November to 4 December; several are also
public in a deposit by Stapleton of 8 December. The LSEARCH words are dated 14 December, the S432
words 15 December 2026.
\item Order $343$: sets on $C_7^3$ with $n=98$ at $k=99,100$ were recorded first in dataset
version~1.0 (25 November 2026), with solverz also public between 30 November and 4 December. The no-set
entries on $C_{343}$ and $C_7\times C_{49}$ for the parameters of Theorem~\ref{thm:343} and
Claims~\ref{cl:dense}, \ref{cl:x343} are credited in the register to solverz (cyclic group, in most
rows) and to this project (on $C_7\times C_{49}$).
\item Order $324$: the eight other abelian groups for $(263,182)$ are no-set entries of the register,
credited to solverz or to this project row by row.
\item Order $486$: the halving step is item C26 of solverz~\cite{SolverzC26} (commits of 6 and 7
November 2026), and the order-$243$ exclusion is credited to this project first on 29 November
2026~\cite{Dataset112}; NEWCRIT2 therefore dates the consequence to 29 November 2026. This note
contributes only the written derivation.
\item The project's own lane records are cited as~\cite{LaneLSEARCH,LaneS432,LaneXCOVER,LaneX343,
LaneSMOOTH,LaneN144,LaneCARRYX,LaneS384B,LanePAtwo,LaneW432,LaneNEWCRIT,LaneNEWCRIT2,LaneNEWLEAN,
LaneNEWLEANtwo,LaneBSNOTE,MainChecks,LaneLEANeight,LaneLAUDIT,LaneEXCRIT,LaneHEX}.
\end{itemize}

\section*{Data and reproduction}
The words are in \texttt{REVIEW/gpt-land/\{S432,LSEARCH,N144,S384B,XCOVER,X343\}/sets/} of the project
repository and in release~1.12. \texttt{rows.csv} in this folder gives the full SHA256 of each file
(for release words, of its canonical JSON entry; see README). Run \texttt{python
paper/sds-432-343/tables.py --check}; each lane folder has its own replay commands. Without the
repository, \texttt{anc/check\_rows.py} in the archive of this paper checks the $47$ words stored in
\texttt{anc/words.json} against \texttt{anc/rows.csv} (SHA256, $|P|$, $|N|$ and exact correlation at
every shift).

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}